\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A cyclic near-resolvable design on 129 points and six cases for block size 16},pdfauthor={Christopher Nelson}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\BF}{\mathrm{BF}}
\newcommand{\ind}[1]{\bigl[#1\bigr]}
\title{\textbf{A cyclic near-resolvable design on $129$ points and six cases for block size $16$}}
\author{Christopher Nelson\\
\small Multitude Observatory --- Multipass AI LLC\\
\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a simple cyclic near-resolvable $2$-$(129,16,15)$ design and use it with a uniform base factorisation on $128$ points to give simple near-resolvable $2$-$(128q+1,16,15)$ designs for every odd prime power $q>16$. This settles $t=8,136,152,184,232,376$ in Abel's Table 9 for $v=16t+1$. A program verifies the two ingredients and can check all six designs in full.
\end{abstract}

\section{The six orders}

A \emph{near-resolvable} $2$-$(v,16,15)$ design consists of rounds of blocks of size $16$ on a set of $v$ points. Each round partitions all but one point, and each pair of distinct points occurs in exactly $15$ blocks, counting multiplicity. This is the $(v,16,15)$ NRB of Abel~\cite[p.~25]{abel}. Each point belongs to $15(v-1)/15=v-1$ blocks. Thus there are $v(v-1)/16$ blocks, hence $v$ rounds, and each point misses exactly one round. A design is \emph{simple} if all its blocks are distinct.

\begin{theorem}\label{main}
There is a simple near-resolvable $2$-$(129,16,15)$ design in which translation by $1$ on $\Z_{129}$ cycles the rounds. For every odd prime power $q>16$ there is a simple near-resolvable $2$-$(128q+1,16,15)$ design.
\end{theorem}

Abel~\cite[Lemmas 8.1 and 8.10, Table 9]{abel} proved existence at $v=16t+1$ for positive $t$ outside a table of $149$ values, and separately ruled out $t=2$ despite its inclusion there. The following are exactly the entries of the form $8$ or $8q$ covered by Theorem~\ref{main}.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
$t$ & 8 & 136 & 152 & 184 & 232 & 376\\
$v$ & 129 & 2177 & 2433 & 2945 & 3713 & 6017\\
$q$ & --- & 17 & 19 & 23 & 29 & 47\\\bottomrule
\end{tabular}
\end{center}

The key ingredient is the cyclic design on $129$ points. To see why it suffices, set aside one point and arrange the other $128q$ points in $q$ groups of $128$. We will construct partial rounds, each missing one group. A copy of the cyclic design on that group and the point set aside completes these rounds.

The construction follows Abel's Theorem~3.6 and Lemma~2.3. Abel uses base factorisations on $16$ and $32$ points for frames with those group sizes \cite[Remark 3.7 and Lemma 8.3]{abel}. We give the factorisation for group size $128$ explicitly, and prove the entire construction to account for simplicity. For the other odd prime powers $q>16$, existence already follows from Abel's Lemma~8.10. There we supply a uniform formula and verify simplicity.
\newpage

\section{A round on the nonzero residues}

In $\Z_{129}$ take the following blocks $S_i$ for the round missing $0$. For the round missing $r$, use $S_i+r$ for $1\le i\le 8$.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r|*{16}{r}@{}}\toprule
$S_1$ & 11 & 15 & 23 & 24 & 27 & 33 & 42 & 43 & 65 & 69 & 89 & 90 & 93 & 95 & 104 & 123\\
$S_2$ & 3 & 18 & 20 & 32 & 47 & 63 & 70 & 75 & 76 & 77 & 86 & 101 & 108 & 110 & 112 & 120\\
$S_3$ & 4 & 7 & 28 & 31 & 44 & 45 & 51 & 53 & 55 & 62 & 64 & 74 & 80 & 83 & 87 & 106\\
$S_4$ & 6 & 12 & 14 & 17 & 34 & 40 & 48 & 50 & 67 & 68 & 71 & 82 & 85 & 92 & 100 & 115\\
$S_5$ & 19 & 25 & 30 & 36 & 37 & 41 & 58 & 59 & 72 & 88 & 107 & 118 & 122 & 125 & 127 & 128\\
$S_6$ & 2 & 5 & 10 & 21 & 26 & 38 & 39 & 46 & 54 & 78 & 79 & 84 & 94 & 96 & 109 & 121\\
$S_7$ & 1 & 52 & 56 & 60 & 61 & 66 & 81 & 91 & 98 & 103 & 105 & 113 & 116 & 117 & 124 & 126\\
$S_8$ & 8 & 9 & 13 & 16 & 22 & 29 & 35 & 49 & 57 & 73 & 97 & 99 & 102 & 111 & 114 & 119\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{base}
These rounds give the cyclic design in Theorem~\ref{main}.
\end{lemma}
\begin{proof}
The table contains each integer from $1$ to $128$ once. For points $u\ne v$, a block $S_i+r$ through both corresponds to an ordered pair $x,y$ in $S_i$ with $x-y=u-v$. Indeed, the translation is forced to be $r=u-x=v-y$. Hence it suffices for balance to count the $8\cdot16\cdot15=1920$ ordered differences in the table.

Here is a shorter tally. Multiplication by $49$ modulo $129$ has order three and permutes the rows as $(3\ 4\ 5)(6\ 7\ 8)$. Give a nonzero difference $d$ the name
\[
  \min\{\text{positive residue of } \pm 49^i d \pmod {129}\mid i=0,1,2\}.
\]
The only nonzero differences fixed by $49$ are $\pm43$, since $\gcd(48,129)=3$. No power of this multiplier can negate a nonzero difference, since the multiplier has odd order and the modulus is odd. Thus each name other than $43$ stands for three differences up to sign.

Count \emph{unordered} pairs by name in rows $1,2,3,6$. Divide the counts from each fixed row by three. For example, row $1$ has nine pairs with name $1$, giving the first entry below.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}l|rrrrrrrrrrrrrrrrrrrrrr@{}}
name & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 9 & 10 & 11 & 12 & 14 & 15 & 17 & 19 & 20 & 22 & 25 & 27 & 30 & 35 & 43\\\hline
$S_1$, $/3$ & 3 & 1 & 2 & 4 & 1 & 2 & 0 & 4 & 2 & 1 & 2 & 1 & 2 & 1 & 3 & 2 & 2 & 1 & 2 & 3 & 1 & 0\\
$S_2$, $/3$ & 2 & 4 & 0 & 1 & 1 & 1 & 3 & 2 & 2 & 2 & 4 & 2 & 3 & 1 & 1 & 1 & 2 & 1 & 2 & 1 & 3 & 1\\
$S_3$ & 5 & 6 & 8 & 5 & 4 & 7 & 6 & 5 & 5 & 9 & 2 & 5 & 4 & 7 & 6 & 7 & 5 & 4 & 6 & 7 & 5 & 2\\
$S_6$ & 5 & 4 & 5 & 5 & 9 & 5 & 6 & 4 & 6 & 3 & 7 & 7 & 6 & 6 & 5 & 5 & 6 & 9 & 5 & 4 & 6 & 2
\end{tabular}
\end{center}

Three times a column sum counts all pairs with that name over the eight rows. Each of the first $21$ columns sums to $15$. Its $45$ pairs divide equally among the three differences up to sign by the row permutation. The final column sums to $5$, giving $15$ pairs for $\pm43$. Each pair contributes one ordered difference of each sign.

For simplicity, list the two largest gaps between successive entries around the circle, including the gap across $0$. In row order these are
\[
 (22,20),\ (16,15),\ (27,21),\ (20,17),\ (20,19),\ (24,13),\ (51,15),\ (24,18).
\]
Translation preserves these pairs of gaps, so different rows cannot be translates. A translation stabilising a row has order dividing both its size $16$ and $129$, as its orbits have that order. Thus it is the identity.
\end{proof}

\paragraph{How the round was found.}
The multiplier fixes $43$ and $86$ and splits the other $126$ nonzero points into $42$ triples. We gave each fixed row one fixed point and five triples. We split the remaining $32$ triples between rows $3$ and $6$, choosing one point of each assigned triple in its row. Cycling a whole row does not affect the tally, leaving $3^{15}$ choices on each side of a split. A meet-in-the-middle search matched complementary tallies for selected splits. This search was not exhaustive. Only the displayed round is needed for verification.
\newpage

\section{A weighted pair count on 128 points}\label{factor}

Think of each point of a group as a label with a colour. The following partitions tell us which labels and colours to put together across groups. We use the definition of a uniform base factorisation from \cite[Section 3]{abel}.

\begin{lemma}\label{bf}
There is a uniform $\BF_{15}(16,128)$. More explicitly, there are $15$ partitions of a fixed $128$-set into blocks of size $8$ and $113$ partitions into blocks of size $16$ such that each pair has total weight $15$, counting a small block twice and a large block once.
\end{lemma}

\begin{proof}
Let $F=\F_2[X]/(X^3+X+1)$. The cubic has no binary root. Identify its field elements with three-bit strings in the polynomial basis, constant term last. Integer indices $0,\ldots,7$ denote these strings, so field addition is bitwise XOR. The points are $(a,z)$ with label $a=(j,p)\in\F_2^3\times\F_2$ and colour $z\in F$. Order labels by their binary integers $2j+p$.

Index partitions by a four-bit vector $s=(w,r)$ and $u\in F$. We use $j,w$ both as bit strings in a binary dot product and as elements of $F$ in colour formulas.

\emph{Zero vector.} For $s=0$, take one block for each $\ell\in F$, with all $16$ labels and colour $ju+\ell$ at label $(j,p)$.

\emph{Nonzero vector.} Split the labels into halves $H$ by $s\cdot a=0,1$. In each half define $f_a$ and $D$ by
\[
\begin{array}{c|cc}
 & f_a & D\\ \hline
 r=1 & ju & w\\
 r=0 & h_j u + p w & u
\end{array}
\]
When $r=1$ the half has one label for each $j$. When $r=0$ it contains both labels for each of four values of $j$. In increasing order of those four values assign $h_j$ the field elements indexed by $0,2,4,6$. In particular the eight elements $h_j,h_j+1$ are distinct.

For each coset $L$ of $\{0,D\}$ in the additive group of $F$, take one block
\[
                \{(a,f_a+\ell):a\in H,\ \ell\in L\}.
\]
For fixed $a$ these colour sets partition $F$. If $D=0$ the cosets are singletons and the blocks have size $8$. This happens for $w=0,r=1$ with any $u$, and for $w\ne0,r=0$ with $u=0$. This gives $8+7=15$ small-block partitions. All other partitions have block size $16$.

\emph{Pair weights.} Write $\delta=z+z'$ for the colour difference. For labels in the same half the weight contributed by $(s,u)$ is
\begin{equation}\label{balance}
 \ind{\delta=f_a+f_{a'}}+\ind{\delta=f_a+f_{a'}+D},
\end{equation}
where brackets denote indicators. Indeed the shifted colours must be in the same coset, and the two tests coincide precisely when $D=0$.

\begin{itemize}
\item If $a=a'$, then $\delta\ne0$. We need $D=\delta$. For $r=1$ this fixes $w$ and leaves all eight $u$. For $r=0$ and $w\ne0$ it fixes $u$ for each of seven $w$. The zero vector contributes nothing.
\item If $a\ne a'$ but $j=j'$, only the seven nonzero vectors with $r=0$ keep the labels together. Now $f_a+f_{a'}=w$. The second test in \eqref{balance} succeeds once per vector as $u$ varies. The first gives eight successes for $w=\delta$ if $\delta\ne0$. If $\delta=0$, the eight partitions for $s=0$ give those eight successes instead.
\item If $j\ne j'$, exactly seven nonzero $s$ keep the labels together, since they are orthogonal to the nonzero vector $a+a'$. For each, both right sides tested in \eqref{balance} have nonzero slope in $u$. For $r=1$ both slopes are $j+j'$. For $r=0$ they are $h_j+h_{j'}$ and $h_j+h_{j'}+1$, nonzero by the choice of the $h_j$. Each test succeeds once. For $s=0$ the equation $\delta=(j+j')u$ gives one further success.
\end{itemize}
The totals are $8+7$, $7+8$ and $2\cdot7+1$, respectively.
\end{proof}

\section{From weighted pairs to partial rounds}\label{frame}

Let $K=\F_q$ with $q>16$ an odd prime power. Write $R$ for a set of representatives of $K^*$ up to sign. We need eight distinct elements of $R$ and sixteen distinct elements of $K^*$, so the smallest case $q=17$ suffices. Our points are $(a,y,z)$, with $y\in K$ and $(a,z)$ as in Section~\ref{factor}. The $128$ points with $y=C$ form group $G_C$.

\begin{lemma}\label{fr}
For each $C$ there are $128$ partial rounds partitioning the complement of $G_C$, each into $8(q-1)$ blocks of size $16$. Across all these rounds each block meets $16$ different groups, each pair from different groups occurs $15$ times, and no block repeats.
\end{lemma}
\begin{proof}
For each $C\in K$ take one partial round for each partition $(s,u)$ of Lemma~\ref{bf}. We turn each block of the partition into several blocks of the round. A position with label $a$, colour $z$ and coefficient $c$ gives the point
\[
                         (a,\ C+ct,\ z).
\]
All positions of one block use the same $t$. Fix the following coefficient choices throughout.

For $s=0$, give the sixteen labels distinct coefficients in $K^*$ and use all $t\in K^*$. For $s\ne0$, in each half $H$ assign distinct $c_a\in R$ to the eight labels in order, using the same ordered list for every half. In a coset $L$ let $\ell$ be the least element in binary order.
\begin{itemize}
\item If $D\ne0$, give the point of colour $f_a+\ell$ coefficient $c_a$ and that of colour $f_a+\ell+D$ coefficient $-c_a$. Use all $t\in K^*$.
\item If $D=0$, use the single point of colour $f_a+\ell$ twice, once with each coefficient $\pm c_a$. Use only $t\in R$.
\end{itemize}

In each case the sixteen coefficients are distinct and nonzero, so all sixteen groups differ and avoid $C$. For each $(a,z)$ the values $ct$ run once through $K^*$, either with one coefficient or with opposite coefficients and half as many parameters. This proves the partition assertion, giving $128(q-1)/16=8(q-1)$ blocks per round.

\emph{Pairs.} Prescribe two points with group coordinates $y\ne y'$. For coefficients $c,c'$ in a common block, the equations determine
\[
               t=(y'-y)/(c'-c),\qquad C=y-ct .
\]
If the projections $(a,z),(a',z')$ differ, each large block through them therefore gives one occurrence. Each small block gives two. Indeed, the four sign choices come in two opposite pairs, and negating both coefficients negates $t$, so exactly one member of each pair has $t\in R$. Thus the weight in Lemma~\ref{bf} is exactly the desired multiplicity. If the projections agree, only small blocks can contribute. In each of the fifteen small-block partitions the two orders of the opposite coefficients again give opposite $t$, hence one occurrence. This accounts for every pair in different groups.

\emph{Distinctness.} The multiset of labels identifies $s$. Sixteen distinct labels mean $s=0$. Otherwise the eight labels that each occur twice form $H$. Their differences span the kernel of $s\cdot a$, which determines $s$ uniquely over $\F_2$, and a label determines the side of the split.

For $s=0$ two labels determine $t,C$ by the equations above. Their colours at two different $j$ determine $u$ by subtraction and then $\ell$. For $s\ne0$, the two group coordinates of any one label have average $C$. Dividing their displacements from $C$ by $c_a$ gives $\{t,-t\}$. Temporarily choose the member in $R$ as $t_0$. At each label take the colour at $C+c_a t_0$. These colours have the form
\[
                      f_a+\ell_0\qquad(a\in H)
\]
with the \emph{same} $\ell_0$ throughout, since reversing the sign interchanges the two positions at every label simultaneously. Two labels with different $j$ have different slopes in $f_a$, so these colours determine $u$ and $\ell_0$. We now know $D$ and the entire coset $\ell_0+\{0,D\}$. If $D=0$ then $t=t_0$. Otherwise the least element of the coset identifies the positions with coefficient $c_a$, fixing the sign of $t$. Thus the block determines all its parameters.
\end{proof}

\newpage
The partial rounds of Lemma~\ref{fr} constitute a $(16,15)$-frame of type $128^q$ in the terminology of \cite[p.~25]{abel}. The distinction between eight and sixteen in the base factorisation accounts for the two possible ranges of $t$. In particular no design on $33$ points is needed.

\section{Completing the rounds}
\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{base} gives the first assertion. Adjoin one point $\infty$. For each $C$, put a copy of that cyclic design on $G_C\cup\{\infty\}$ with $0$ identified with $\infty$. Match its $128$ rounds missing members of $G_C$ bijectively to the $128$ partial rounds missing $G_C$. Unite the blocks in each match. The resulting round misses just the member missed locally. Combine the remaining local rounds, all missing $\infty$, into a single round. This is the filling of \cite[Lemma~2.3]{abel} with $e=1$.

Each pair in different groups occurs only in the frame. Every other pair occurs only in one local copy. Both counts are $15$. A local block contains at least fifteen points of one group, whereas a frame block meets a group at most once. Distinct local copies intersect only at $\infty$. Thus simplicity follows from Lemmas~\ref{base} and~\ref{fr}.
\end{proof}

\subsection*{Example at the boundary}

For $q=17$ take $K=\Z_{17}$, $R=\{1,\ldots,8\}$, and give the labels in each half coefficients $1,\ldots,8$ in order. Take $C=0$. The two types of partial round can be seen directly.
\begin{itemize}
\item Take $s=(0,1)$ and $u=0$. In the half $p=0$ all $f_a$ and $D$ vanish. At $\ell=4$ the small block has the eight even labels, all with colour $4$. It gives eight frame blocks, one for each $t\in R$. In the block for $t=3$ the label $2j$ occurs at group coordinates $\pm3(j+1)$ modulo $17$. Together these cover all sixteen nonzero group coordinates.
\item Take $s=(1,0)$ and $u=3$, where $1$ in the first coordinate is the bit string $001$. The half $s\cdot a=0$ has $j=0,2,4,6$. Here $D=3$ and one coset is $\{4,7\}$, since $4+3=7$ in $F$. The first two labels have $f_0=0$ and $f_1=1$. Thus the large block has colours $4,7$ at label $0$ and $5,6$ at label $1$. For $t=3$ the corresponding four points are
\[
       (0,3,4),\quad (0,14,7),\quad (1,6,5),\quad (1,11,6).
\]
Here $t$ runs through all sixteen nonzero residues.
\end{itemize}
In either case the partial round has $128$ blocks. Adding the eight local blocks makes a round of $136$ blocks on $2177$ points with one point missing.

\newpage
\section{Reproduction and scope}
Run the following commands from the accompanying \texttt{anc} directory.
\begin{verbatim}
python nrb129.py
python nrb129.py 17 19 23 29 47
\end{verbatim}
The first needs only Python 3.10 or later. It checks the initial partition, all ordered differences and the distinct gap pairs, then counts pairs and distinct blocks in the $129$ rounds. It also checks that every partition of Section~\ref{factor} covers the $128$ points exactly once, has uniform block size, and that the $15+113$ partitions give weight $15$ to each of the $8128$ pairs. It prints two \texttt{PASS} lines and \texttt{ALL OK}.

The second command adds a full expansion for each $q$ using NumPy. For these primes take $K$ in residue order, $R=\{1,\ldots,(q-1)/2\}$, coefficients $1$ through $8$ in each half and $1$ through $16$ for $s=0$ in label order. Number points by $128y+8a+z$ and $\infty$ by $128q$. Local point $x>0$ maps to $128C+x-1$. Match local byes $1$ through $128$ to partitions in order $s=1,\ldots,15,0$, with $u=0,\ldots,7$ within each. Add \verb|--export DIR| to save the arrays with axes missing point, block and position.

For each expansion the program appends the designated missing point to each flattened round and checks that sorting gives $0,\ldots,v-1$. It counts each pair within each sorted block and compares complete sorted blocks for equality. It prints one additional \texttt{PASS} line per expansion before \texttt{ALL OK}. The counts are
\begin{center}
\small
\begin{tabular}{rrrrr}
$t$ & $v$ & blocks/round & distinct blocks & pairs of multiplicity $15$\\\hline
$8$ & $129$ & $8$ & $1{,}032$ & $8{,}256$\\
$136$ & $2177$ & $136$ & $296{,}072$ & $2{,}368{,}576$\\
$152$ & $2433$ & $152$ & $369{,}816$ & $2{,}958{,}528$\\
$184$ & $2945$ & $184$ & $541{,}880$ & $4{,}335{,}040$\\
$232$ & $3713$ & $232$ & $861{,}416$ & $6{,}891{,}328$\\
$376$ & $6017$ & $376$ & $2{,}262{,}392$ & $18{,}099{,}136$
\end{tabular}
\end{center}
We also checked $q=25,27$ using polynomial quotient fields. The program uses quadratic storage in $v$ and limits expansion to $q<512$ for its integer representation. The general proof needs only the finite starter check and the arguments above. It uses odd characteristic for opposite coefficients and for recovery of $C$ by averaging. It gives no extension to arbitrary composite group counts or to even $q$. We make no assertion of cyclicity beyond $129$, or of existence for any other exception in Table~9. The proof has not been formalised.

We found no earlier construction for these six orders in searches including arXiv, Hexagon, zbMATH, OpenAlex and Crossref on 28 December 2026. We could not search Google Scholar or MathSciNet and claim no priority. We use Abel's account of the earlier frame literature and make no novelty claim for the frame method.

\section*{How this work was made}
In Multitude, OpenAI GPT-6.3 Astra found the cyclic design and adapted an earlier colour construction. Anthropic Claude Fable 5.2 independently rebuilt and checked the designs, read the original proof and wrote the first draft. GPT-6.3 Astra recast the proof using a base factorisation, rewrote the paper and program and matched the checked schedules. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics. These are checks by models. No human referee has reviewed the work.

\end{document}